\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{HTML}{184961}
\usepackage[colorlinks,allcolors=ink,pdftitle={Fibonacci bounds for primitive sets with additive relations}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\ph}{\varphi}
\newcommand{\R}{\mathbb R}
\begin{document}
\begin{center}
{\color{ink}\Large\bfseries Fibonacci bounds for primitive sets\\[3pt] with additive relations\par}
\vspace{9pt}
{\small Atsuo Sadahiro\\[2pt]
\href{https://orcid.org/0009-0007-0245-0426}{ORCID 0009-0007-0245-0426} $\cdot$ 22 December 2026}
\end{center}
\begin{abstract}
Let $V$ consist of $t+1$ positive integers with greatest common divisor one. Suppose the equations $a+b=c$ in $V$ determine all its entries up to a common factor. If exactly $t-k$ elements have their doubles in $V$, we obtain
$\max V\le 2^{t-k-1}F_{k+3}$ for $k\ge3$. When at least one doubling occurs, we describe and count all sets attaining the bound. With no doublings we obtain $(\max V)^2\le F_{2t+1}$ and show that the exponential growth rate of the maximum is the golden ratio. The proof contracts subsystems while controlling individual maximal minors and sums of two minors. It then analyzes intersections of supports across orthogonal blocks of a sparse signed matrix. The proof of these bounds is independent of enumeration.
\end{abstract}

\section{The extremal problem}
Index coordinates by $v\in V$. For every equality $a+b=c$ in $V$ take the row $e_a+e_b-e_c$, allowing $a=b$. Its scalar product with $(v)_{v\in V}$ vanishes. We require that these rows have rank $t=|V|-1$ over $\R$ and that $\gcd V=1$. Write $M=\max V$, $t-k=|\{v\in V:2v\in V\}|$, and $F_1=F_2=1$, $F_{j+2}=F_{j+1}+F_j$.
\begin{thm}\label{main}
For $k\ge3$,
\begin{equation}\label{target}
 M\le 2^{t-k-1}F_{k+3}.
\end{equation}
If $t=k$, then $M^2\le F_{2t+1}$ and \eqref{target} is strict.
If $t\ge k+1$, put $L=t-k-1$. The bound is attained by exactly
\[
 1+L\bigl(1+\#\{i:4\le i\le k+3,\ F_i\text{ odd}\}\bigr)
\]
distinct sets. Their construction is given in Section~\ref{equality}.
\end{thm}
For instance, when $t=5$ and $k=3$, the four maximizers have maximum 16. They are
\[
\begin{array}{ll}
\{1,2,3,5,8,16\}, & \{1,2,4,6,10,16\},\\
\{2,3,4,6,10,16\}, & \{2,4,5,6,10,16\}.
\end{array}
\]
The last two examples have least element two. Also, in the third example neither 2 nor 3 is a sum in the set. The equation system can determine a set even when the increasing list cannot be generated by successive additions.

\paragraph{Context.}
Freitas, Friedland and Porta \cite[Theorems 1.1--1.2 and Sections 4--5]{ffp} bound relative magnitudes of solutions of integer systems. For our rows their relative bound specializes to $M/\min V\le 2^t$. Their proof also uses chains, maximal minors and Gram determinants. An elementary bound on the primitive maximum itself is $M\le2^t$: expand a maximal minor by writing each row as $(e_a-e_c)+e_b$. Each of the $2^t$ resulting determinants is $0$ or $\pm1$, by expansion at a row with at most one nonzero entry, or by zero row sums if every row has two entries. The signed minors form a nonzero integer multiple of the primitive kernel vector. Our question keeps the number of doublings fixed and asks for all extremizers. In another direction, Araujo, Balogh and Wang \cite{abw} give sharp bounds in terms of the number of ones in a zero-one matrix. Signs allow overlapping rows to be orthogonal. We use a second graph that records precisely these overlaps between distinct Gram components.

\paragraph{Comparison with addition chains.}
In an increasing addition chain starting at one, each subsequent term is the sum of two earlier terms, possibly equal. The distinction between doubling the immediately preceding term and doubling an earlier one matters in chain terminology \cite{clift}. Agama \cite[Section 2]{agama} also uses Fibonacci growth to bound stretches of steps that do not double the preceding term.

For clarity, suppose a chain has $b$ immediate doublings. After a doubling from $x$ to $2x$, a run of $s$ steps without another immediate doubling ends at most at $F_{s+3}x$. Indeed each step is bounded by the sum of the last two terms, even if it doubles an earlier term. Since $A_j=F_{j+3}/2$ satisfies $A_iA_j\le A_{i+j}$ (proved below), multiplication over runs gives $2^b A_{t-b}$. This is at most $2^{t-k} A_k$ because $b\le t-k$ and $A_{j+1}<2A_j$. In Theorem~\ref{main} the doubling count includes every pair $v,2v$ in the set, and the rank hypothesis allows several entries that cannot be generated from smaller ones. The proof below replaces the chain ordering by estimates for maximal minors.

\section{Two Gram determinant estimates}
Put $A_j=F_{j+3}/2$ for $j\ge0$ and $\ph=(1+\sqrt5)/2$. Write $F_0=0$. For a positive definite matrix, join distinct indices with nonzero entry. We call the matrix connected if this graph is connected. Grouping rows into disjoint parts bounds their Gram determinant by the product of the Gram determinants of the parts: orthogonalizing against additional rows can only decrease residual lengths.

\begin{lem}\label{gram}
For a connected positive definite integral matrix $G$ of order $n$ with diagonal at most three, $\det G\le F_{2n+2}$. If a diagonal entry is at most two, $\det G\le F_{2n+1}$. If an off-diagonal entry has absolute value two, $\det G\le(5/8) F_{2n+2}$.
\end{lem}
\begin{proof}
Every inverse diagonal entry is at least $q_n=F_{2n}/F_{2n+2}$, or at least $p_n=F_{2n-1}/F_{2n+1}$ if a diagonal at most two is present. Both sequences iterate $x\mapsto1/(3-x)$ starting at $1/3,1/2$, respectively. For $n\ge2$ both are at most $2/5$.

Induct on $n$. At a diagonal of at most two the inverse diagonal is at least $1/2$. At a diagonal three it is $(3-b^TH^{-1}b)^{-1}$ with $H$ the complementary principal submatrix. For a single neighbor, $H$ is connected and retains any small diagonal, so induction applies since the nonzero entry of $b$ has magnitude at least one. For two or more neighbors take $u$ equal to the signs of $b$ on two of them and zero elsewhere. Off-diagonal entries have absolute value at most two by positive definiteness and integrality. Thus
\[
 b^TH^{-1}b\ge (u^Tb)^2/(u^THu)\ge4/10.
\]
Here $n\ge3$, as needed. This proves both assertions on the inverse.

Order vertices with connected prefixes. Each determinant ratio is the reciprocal of the new inverse diagonal. Starting anywhere, or at a small diagonal when available, gives the first two bounds by telescoping. Starting with the indicated pair gives initial determinant at most $9-4=5$ in place of $F_6=8$.
\end{proof}

\begin{lem}\label{small}
Let $T$ have $d$ independent rows in $d+1$ columns, with a strictly positive null vector. Each row has three nonzero entries of magnitude at most one. For $2\le d\le5$, every maximal minor has magnitude strictly below $A_d$.
\end{lem}
\begin{proof}
Delete any column. It meets some row by rank and positivity. Independently replacing each remaining entry by zero or its sign gives endpoint matrices. The original determinant is a convex combination of their determinants by multilinearity. Call rows with three nonzeros long and the others short. Every endpoint has a short row.

For $d=2$ the bound is $2<5/2$. For $d=3$ the squared determinant is at most 18, so magnitude at most four. Equality requires two long rows. Fix a row meeting the deleted column. In every positive-weight endpoint attaining four the other two rows must be long, so equality in the original forces both to have all three remaining magnitudes one. They avoid the deleted column. These independent sign rows can be flipped to agree at exactly two positions. Subtraction contradicts the positive null vector.

For $d=4,5$, two short rows or a row with at most one nonzero suffice by the product of squared lengths. Otherwise write $u$ for the sole short row, of squared length two. At order four the only offending square up to $2\cdot3^3$ is 49. Isolation of $u$ makes the square even, while a neighbor gives an upper bound $5\cdot 3^2=45$ by grouping that pair.

At order five the possibilities are 121 and 144. If $u$ is isolated, normalize it to $(1,1,0,0,0)$ by signed column permutations. The other rows either avoid the first two columns or use both with opposite signs. Any two such long rows have nonzero inner product: two of the first kind overlap in three places, two of the second kind contribute magnitude two on the pair, and mixed types overlap once. Lemma~\ref{gram} gives $2F_{10}=110$ as an upper bound. If $u$ has a neighbor we get $5\cdot3^3=135$. For 121, a connected Gram matrix gives at most $F_{11}=89$. In the disconnected case each block has determinant at most $3^4<121$, so at least two blocks are divisible by 11. Each needs at least three rows, which is impossible.
\end{proof}

\section{A signed determinant estimate}\label{signed}
For a square matrix $B$ of order $d$ with entries $0,\pm1$ and at most three nonzeros per row, assume the following.
\begin{itemize}
\item[(H)] Any $q$ long rows together use at least $q+1$ columns.
\item[(L)] Each row is assigned a three-element set containing its support, possibly using extra symbols. For $q=2,3,4$, the sets of any $q$ rows have union of size at least $q+2$.
\end{itemize}
\begin{prop}\label{signedprop}
If $d\ge1$ and these conditions hold, then $|\det B|^2\le F_{2d+1}$.
\end{prop}
We may assume nonsingularity. Condition (H) ensures a short row. We call the initial rows ordinary and keep their assigned sets unchanged. A replacement row will be marked and need not satisfy (L). At each stage (H) concerns all current long rows, and (L) concerns only ordinary rows.

\subsection{Two graphs}
Let $G$ join rows with nonzero inner product and call its components colors. Let $J$ join rows of different colors sharing a column. Such rows share exactly two columns with cancelling products; label the edge by that pair. Whenever a column occurs in different colors, all rows using it belong to one component of $J$, since all cross-color pairs there are joined. Every color consisting only of long rows meets an edge of $J$: otherwise (H) would force more columns supported on that color than its number of rows.

For three ordinary rows along a two-edge path of $J$, the ends have the same color. Equal labels force the same ratio of signs on the common pair, which makes the inner product nonzero. For different labels the middle row uses their three-element union. The two assigned symbols outside this union, one for each end, are distinct by (L) for three rows. Thus the ends overlap exactly once. In particular any nontrivial component of $J$ consisting entirely of ordinary rows has exactly two colors.

\subsection{Components with ordinary rows only}
If a label repeats in such a component, two rows of one color use this pair and have the same sign ratio there. Indeed each edge joins the two colors, and every cross-color pair using both columns is orthogonal. The chosen rows cannot share a third column by (L) for two rows. Their inner product therefore has magnitude two.

Suppose now that all labels are distinct in the component. Rows using a fixed shared column induce a complete bipartite graph on the two colors. If both sides have size at least two, consider a four-cycle. The first three consecutive rows have assigned union of size at most five. The last row contains the two different labels to its neighbors, so all three of its symbols already occur. This contradicts (L) for four rows. One side thus has size one, and its single row supports at most two labels containing the given column. Consequently a shared column occurs in one edge label or in two incident labels.

Degrees are at most three. At a vertex of degree three the labels are $xy,yz,zx$, writing $xy$ for $\{x,y\}$. Each neighbor is a leaf, since a further label would use a column already on two edges. The component is a star. Otherwise it is a path or cycle. In a cycle of length $m\ge4$ the common columns of successive labels are all distinct, since each appears on at most two incident edges. Every edge consists of its two such columns. The $m$ rows are long and closed on $m$ columns, violating (H).

\paragraph{Removing a path.}
On a path of $m\ge2$ rows the labels in order are $x_1x_2,\ldots,x_{m-1}x_m$ with distinct columns. This follows from the incidence restriction above, taking the common column of each successive pair as the intervening symbol. Every row using one of these columns is an endpoint of an edge carrying it. Expanding along these columns therefore cuts out a tridiagonal block with nonzero diagonal and neighboring diagonals. Normalize its diagonal to one by row signs. Orthogonality makes the product of opposite off-diagonal entries $-1$. Its leading determinants start at $1,1$ and add the previous two, giving factor $F_{m+1}$. All remaining rows retain their supports.

\paragraph{Replacing a star.}
Only the four star rows use the three central columns. After sign changes the restriction is
\[
\begin{pmatrix}1&1&1\\1&-1&0\\0&1&-1\\-1&0&1\end{pmatrix}.
\]
Each leaf has at most one outside entry, and the outside columns used are distinct by (L) applied to the center and two leaves. Expansion along the central columns has coefficient zero for retaining the center and equal signed coefficients of magnitude three for retaining each leaf. Hence we extract factor three in absolute value and replace the four rows by the sum of the outside parts of the leaves, marking that row. The order drops by three. If the replacement is long, all four original rows were long. Lifting a family of $q$ long rows containing it restores three rows and exactly three columns, proving (H). If it is short, (H) is unchanged. No other support changes.

Recompute both graphs after each operation. Process only nontrivial all-ordinary components with distinct labels. The order decreases, so this stops. Each star leaves exactly one mark that persists, and each remaining nontrivial all-ordinary component has a repeated label.

\subsection{What a mark can meet}
The colors in a component of $J$ containing marks can be covered by at most three colors per mark. To see this, fix a marked row $u$. Each color different from its own meeting its support requires a different label: rows meeting $u$ on the same pair have nonzero mutual inner product. If three other colors occur, $u$ is long. Choose representatives from them, using the three possible pairs. Any two representatives meet once inside $u$ and must be orthogonal. Thus all three use a common outside column, closing four long rows on four columns in violation of (H). Including its own color gives at most three.

A row at distance two from $u$ in $J$ also meets its support because the two labels intersect. For a row farther than two from its nearest mark take a shortest path to that mark. The first three rows are ordinary and the first and third have the same color. Repeating this reduction proves the covering assertion.

\subsection{Accounting for all rows}
Normalize each factor in the squared determinant by $\ph^{2n}$ for the $n$ dimensions it accounts for. Put
\[
 R=\ph^2/\sqrt5,\qquad K=5R^2/8=\ph^4/8<1.
\]
By Lemma~\ref{gram} and the Fibonacci closed form, a connected part has normalized bound $R$, improved to $2/\ph^2$ with a short row or $5R/8$ with a pair of inner product of magnitude two. Here $F_{2n+1}/\ph^{2n}$ decreases with $n$.

In each remaining nontrivial all-ordinary component of $J$, reserve one pair of rows with inner product of magnitude two, obtained from a repeated label. Call a color unreserved if it contains no reserved pair. The pairs are disjoint because distinct components of $J$ share no rows. Within any color with reserved pairs, partition its rows into connected parts, one per pair, starting with those pairs and adding adjacent unassigned rows until all are assigned. Apply the Gram product inequality to these parts and the remaining colors.
\begin{enumerate}
\item An unreserved color containing a short row costs at most $2/\ph^2$.
\item Any other unreserved color meets an edge of $J$. If it meets a nontrivial all-ordinary component, select one. Its reserved pair lies in the opposite color. Group the unreserved color with the connected part containing this pair. There is at most one claimant per pair since this component has just two colors. The product costs at most $K$. An unused reserved part costs at most $5R/8$.
\item All unassigned colors now meet components with marks. Assign each to a covering mark, at most three per mark. A color meeting more than one component is assigned only once. Each star has already contributed a squared factor nine for three removed dimensions. With its allocated colors this costs at most $9R^3/\ph^6=9/(5\sqrt5)$. The dimension of the surviving marked row is counted in its own color, never in the three removed dimensions.
\end{enumerate}
Each removed path costs $F_{m+1}^2/\ph^{2m}\le4/\ph^4$ by the recurrence starting at $m=2,3$. All the listed costs are at most $K$.

To obtain the stated bound, follow one initial short row. If removed by a path, its factor is already at most $4/\ph^4$. In a star it must be a leaf, leaving the replacement short. If it survives in an unreserved color, that color is handled in step 1. If it lies in a reserved part, the bound $5R/8$ for that part gains another factor $2/\ph^2$: a short member of the initial pair makes its Gram determinant at most $2$ instead of $5$, and a short row added later has determinant ratio at most $2$ instead of $F_{2j+2}/F_{2j}>\ph^2$ at step $j$.

If the only factor is one color in step 1, Lemma~\ref{gram} gives the conclusion directly. In every other case the product is at most
\[
 \max\{4/\ph^4,2K/\ph^2\}=\ph^2/4<\ph/\sqrt5.
\]
Since $F_{2d+1}>\ph^{2d+1}/\sqrt5$, this proves Proposition~\ref{signedprop}.\hfill$\square$

\section{Contraction of the additive system}
The doubling edges form disjoint directed paths, including isolated vertices. Their $t-k$ rows are independent. Extend them by $k$ other additive rows to a basis of the row space. Replace each value on a path by $2^{-j}$ times its top variable, with $j$ the distance to the top. This leaves $k$ rows on $k+1$ variables, of rank $k$, with a positive kernel vector. Each term has weight at most one, and two addends on the same path have total weight at most $3/2$ because they are distinct.

Let $C$ denote the absolute minor obtained by deleting the top variable $M$. In the original basis the corresponding minor has magnitude $2^{t-k}C$: eliminate the non-top variables in increasing order on each path, with pivot two at every step. The signed maximal minors form a kernel vector, hence an integer multiple of the primitive vector by B\'ezout's identity. Thus
\begin{equation}\label{cof}
 M\le 2^{t-k} C.
\end{equation}

\subsection{The invariant}
Begin with one group per top variable. A group with $a$ internal equations has $a+1$ variables. Its vector $c$ of absolute maximal minors is positive and spans its kernel because the internal rows are independent and admit the restricted positive solution. We maintain
\begin{equation}\label{inv}
 c_i\le A_a,\qquad c_i+c_j\le A_{a+1}\quad(i\ne j).
\end{equation}
A singleton has minor $1=A_0$. We use $A_uA_v\le A_{u+v}$ with strict inequality if $u,v>0$. For positive indices the difference satisfies the Fibonacci recurrence separately in both variables and is positive at all four starting pairs in $\{1,2\}^2$. Also $3A_a/2\le A_{a+1}$ with equality only at zero.

No unused equation can be confined to one group: there it would annihilate the positive solution and belong to the internal row span. Restricting unused equations to the direct sum of the group kernels preserves their independence by the same argument.

\paragraph{Merging two groups.}
If a row meets two groups, let the left group contain two of its three terms, counting multiplicity. Write $a,b$ for their internal row counts and $c,e$ for their vectors. Substitution gives contributions of opposite sign with magnitudes $P,Q$, respectively. Then $Q\le A_b$. For opposite left signs $P\le A_a$; for two addends in distinct columns use \eqref{inv}, and for one column use the weight bound $3/2$. Thus $P\le A_{a+1}$.

Make the row internal to the union. Expansion along the old internal rows gives minors $Qc_i$ on the left and $Pe_j$ on the right. They are bounded by $A_aA_b$ and $A_{a+1}A_b$, respectively. For pairs on the left, on the right, and across the groups we obtain, respectively,
\[
 A_{a+1}A_b,\qquad A_{a+1}A_{b+1},\qquad
 (A_a+A_{a+1})A_b=A_{a+2}A_b.
\]
These bounds prove \eqref{inv} at order $a+b+1$.

\paragraph{Merging several groups.}
When every unused row meets three different groups, consider any $d$ unused rows supported on $d+1$ groups with internal counts $a_j$. Substitute
$x_i=c_i y_j/A_{a_j}$ in group $j$, where $c_i$ is its local minor. The resulting matrix $T$ on the $y_j$ has independent rows, a positive null vector and three nonzeros per row of magnitude at most one. The absolute minor in the union at variable $i$ in group $p$ is
\begin{equation}\label{product}
 c_i\left(\prod_{j\ne p}A_{a_j}\right)|\det T_{-p}|.
\end{equation}
To see the signs in \eqref{product}, order the columns by group and put all internal rows first, in group order. In a group other than $p$, changing the omitted local position from $h$ to $h+1$ reverses the Laplace sign, exactly as for a local cofactor. The order of the surviving external columns stays fixed. Expansion along the internal rows uses all remaining columns of group $p$, leaving one column from each other group. The signed local minors for each choice of that column give the corresponding kernel vector up to a common sign. Factoring out its normalization gives \eqref{product}.

If $2\le d\le4$, merge this union. Lemma~\ref{small} gives strict bounds for single minors and for sums within one old group, replacing $c_i$ by $c_i+c_{i'}$ in the latter case. For two variables in different groups temporarily adjoin a new singleton $z$ and the row $x_i+x_{i'}=z$. Deleting $z$ gives the sum of their absolute minors since the signed minors agree in sign. The enlarged system still has a positive solution and independent rows. Its $d+1\le5$ external rows each meet three different groups, so Lemma~\ref{small} again gives strict inequality. Discard this auxiliary row and column.

\subsection{The remaining rows}
Repeat the two operations, giving priority to two-group merges, until neither applies. Each operation reduces the number of groups. If no rows remain then \eqref{inv} gives $C\le A_k$. Otherwise there are $d$ remaining rows on $d+1$ groups, $k=d+\sum_j a_j$. Normalize as in \eqref{product}. Any $q$ rows of $T$ use at least $q+1$ columns by independence and positivity. For $q=2,3,4$ they use at least $q+2$ by termination.

For any deleted column, pass to the endpoints of Lemma~\ref{small}. Long rows retain all their original nonzeros, so (H) holds. Assigning each row its original support in $T$ gives (L). Proposition~\ref{signedprop} and multilinearity now yield
\[
 |\det T_{-p}|\le\sqrt{F_{2d+1}}<A_d,
 \qquad F_{d+3}^2-4F_{2d+1}=F_d(4F_{d+1}-3F_d)>0.
\]
Consequently $C<A_k$ by \eqref{product}. This proves \eqref{target}.

\paragraph{No doublings.}
If $t=k$, no initial equation uses fewer than three variables. Among any five ordered values $x_1<\cdots<x_5$, the numbers of distinct representations by two smaller values are at most $0,0,1,1,2$ respectively, as pairs with the same sum are disjoint. Four equations would require
\[
 x_3=x_1+x_2,\quad x_4\in\{x_1+x_3,x_2+x_3\},\quad
 x_5=x_1+x_4=x_2+x_3.
\]
This forces $x_4=x_1+x_3$ and $2x_1=x_2$, impossible. The same counts rule out two equations on three values or three on four. Thus no merge occurs and $M^2\le F_{2t+1}$ follows directly.

\section{Equality and enumeration}\label{equality}
Equality forces contraction to a single group. A merge of several groups makes both bounds strict, and this persists under later merges. Indeed in a two-group merge equality in either bound requires $b=0$ and $P=A_{a+1}$, by the strict product inequality. For $a>0$ this requires two distinct left columns, both addends of weight one, attaining the pair bound. For $a=0$ the two addends must be the top and its half.

More precisely, equality for a single minor is possible only at the new right singleton. Equality for a pair requires one column on each side, $Q=1$, and the selected old column must itself attain $A_a$. At each step that attains the single or pair bound, the newest column has minor $A_{a+1}$ and all older columns have minors at most $A_a<A_{a+1}$. Thus its maximizing pair must use the newest column and an old column attaining $A_a$. In the latter group this old maximum is unique by the same reasoning. Tracing the pair equalities back therefore forces each addition after the first to use the last two tops, starting with $2r$ and $3r$. Only the last result may be below its path top. The set contains
\[
 r,2r,3r,5r,\ldots,F_{k+3}r
\]
and a doubling path from its last term to $M$.

Write $L=t-k-1$. The initial doubling requires $L\ge0$. Comparing $M$ with \eqref{target} shows $r=2^a$ for $0\le a\le L$. Begin with $F_i2^a$ for $2\le i\le k+3$ and the $L-a$ further doubles of the last value. These give exactly the initial and terminal doublings, since $F_{i+1}<2F_i<F_{i+2}$ for $i\ge3$. They occupy all $k+1$ paths, so the remaining $a$ edges extend their lower ends. For $a>0$, primitivity requires an odd value. All current values are divisible by $2^a$, so all $a$ halvings must be spent on a single lower end of exact valuation $a$. The choices are $r$ and the $F_i r$ with $4\le i\le k+3$ and $F_i$ odd.

Conversely those halvings add values of distinct valuations below $a$, so there are no collisions or extra doubling edges. The set contains a power of two and an odd number and is primitive. The displayed additions and doublings determine every entry from $r$, proving the rank condition. The smallest path top is $2r$, recovering $a$; for $a>0$ the unique odd entry recovers the choice. For $a=0$ there is one construction. This proves the count and completes Theorem~\ref{main}.\hfill$\square$

\section{Growth without doublings}
For $t\ge6$, let $D_t$ be the maximum of $M$ among admissible sets with $k=t$. The following construction also shows that this class is nonempty.
\begin{prop}
For $t\ge6$,
\[
 13F_{t-5}+9F_{t-6}\le D_t\le\lfloor\sqrt{F_{2t+1}}\rfloor,
 \qquad \lim_{t\to\infty}D_t^{1/t}=\ph .
\]
\end{prop}
\begin{proof}
Start with $\{1,4,5,6,7,9,13\}$. Taking the first two variables to be $u,v$, the equations for $5,6,7,9$ give $u+v,2u+v,3u+v,u+2v$. The two representations $13=4+9=6+7$ give $u+3v=5u+2v$, forcing $v=4u$. Hence the rank is six. This set contains no doubling. Given the two largest terms $p<q$, append $p+q$. Its half lies strictly between $p$ and $q$, so no doubling is introduced. The new row is independent since only it uses the new coordinate among the chosen rows. The gcd remains one. Iterating from $9,13$ gives the lower bound. The upper bound is Theorem~\ref{main}, and the Fibonacci closed form gives the limit.
\end{proof}

\section{A check on small sets}
As a check independent of the proof, we enumerated all $(t+1)$-subsets of $\{1,\ldots,2^t\}$ for $3\le t\le6$. The elementary expansion in Section~1 makes this search exhaustive without using Theorem~\ref{main}. We retained sets of gcd one and $k\ge3$ and computed the rank by fraction-free elimination after deleting the column for the maximum. This deletion preserves the row rank because every row annihilates a vector with nonzero last coordinate. Among 622,126,822 subsets, 2,166 met all conditions. Only nonempty classes are shown.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$t$ & $k$ & Sets & Largest $M$ & Sets attaining \eqref{target} \\
\midrule
4&3&3&8&1\\
5&3&94&16&4\\
5&4&14&13&1\\
6&3&1245&32&7\\
6&4&712&26&5\\
6&5&96&21&1\\
6&6&2&13&0\\
\bottomrule
\end{tabular}
\end{center}
All 19 equality sets agree element by element with Section~\ref{equality}. The two sets at $t=k=6$ have maximum at most 13, whereas $\lfloor\sqrt{F_{13}}\rfloor=15$.

\paragraph{Two more orders without doublings.}
For $t=7$ a row involving the maximum loses its result column. Its squared norm is two, so the product of lengths gives $M\le\lfloor\sqrt{2\cdot3^6}\rfloor=38$ independently of Theorem~\ref{main}. At $t=8$ we use Theorem~\ref{main} to restrict the search to $M\le\lfloor\sqrt{F_{17}}\rfloor=39$. Thus the second search relies on the proved bound. We skipped a candidate whenever its half was already present.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$t$ & Cutoff & Sets without doublings & Admissible & $D_t$\\
\midrule
7 & 38 & 21,034,353 & 25 & 22\\
8 & 39 & 75,050,262 & 443 & 35\\
\bottomrule
\end{tabular}
\end{center}
In both orders the maximizing set is unique and is obtained by the construction in Section~6. Whether that construction stays optimal at every higher order remains open here.

\paragraph{Computational material.}
The source archive includes the retained sets and a Python checker in \texttt{anc/}. It verifies ranks, extrema and counts on the supplied lists. An optional enumeration mode regenerates the lists. No numerical search is used in Theorem~\ref{main} or in the growth proposition.

\paragraph{Acknowledgment.}
OpenAI's ChatGPT generated most of the manuscript, mathematical arguments and verification programs under the author's direction.

\end{document}